\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A cyclotomic Gaussian radical minimum: sharp liminf and arithmetic oscillation},pdfauthor={Robert Barritz}}
\newcommand{\G}{G}
\newcommand{\K}{K}
\newcommand{\eps}{\varepsilon}
\newcommand{\dc}{\delta_{\mathrm{cyc}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{A cyclotomic Gaussian radical minimum:\\sharp liminf and arithmetic oscillation}
\author{Robert Barritz\\{\small Prepared with substantive AI assistance}}
\date{Preprint draft 2-candidate --- 26 October 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $\dc(B)$ be the least positive value of $|x+y-z|$, where
$x,A,c$ are nonzero Gaussian integers, $y^2=A$ with
$y\notin\mathbb Q(\mathrm i)$, and $z=c\omega$ or $c\omega^2$ for
$\omega=(-1+\mathrm i\sqrt3)/2$, subject to
$\max(|x|,|A|,|c|^3)\le B$.
Both square roots and both non-Gaussian cubic branches are admitted.
We prove that $\dc(B)=\Theta(B^{-4/3})$ and that its scaled lower
limit is $1/(4\sqrt3)$, whereas its scaled upper limit is at least
$\sqrt{2+\sqrt3}/(4\sqrt3)$. Thus the minimum has no single leading
asymptotic constant. The sharp lower limit is approached by integral
Pell constructions with densely variable rational scales. An explicit
finite-height lower bound follows from discrete norm-unit levels
and a gap for nonunit Gaussian resultants. Zero conjugates and reducible
branch products are included. The results retain candidate status
under AIM-R v2.6; the exact upper limit is not determined.
\end{abstract}
\section{Introduction}
Small differences of algebraic radicals are constrained by their conjugates.
We study a finite Gaussian-integer minimum whose power law is sharp while
its leading scale oscillates. Both the construction approaching its sharp
lower limit and the obstruction between favorable heights use the real
quadratic unit $\eps=2+\sqrt3$.

Put $G=\mathbb Z[\mathrm i]$ and $K=\mathbb Q(\mathrm i)$, and let
$\omega=(-1+\mathrm i\sqrt3)/2$. For $B\ge1$, admit all nonzero
$x,A,c\in G$, all roots $y^2=A$ with $y\notin K$, and both choices
$z=c\omega,c\omega^2$, with
\[
 H(x,A,c)=\max\{|x|,|A|,|c|^3\}\le B.
\]
Define $\dc(B)$ to be the least \emph{positive} $|x+y-z|$ in this
set. These are ordinary complex moduli, rather than squared Gaussian norms.
The set is finite and nonempty, as is also checked below. No positivity or
real-radicand convention is imposed. The element $y$ has minimal radical
order two over $G$, and each selected $z$ has minimal radical order three:
its cube is Gaussian while its first two powers are not. Its field degree
over $K$ is two. Thus minimal radical order is not being used as a synonym
for field degree.

\begin{theorem}\label{thm:main}
For the complete domain just defined,
\[
 \dc(B)=\Theta(B^{-4/3}),\qquad
 \liminf_{B\to\infty}B^{4/3}\dc(B)=\frac1{4\sqrt3},
\]
and
\[
 \limsup_{B\to\infty}B^{4/3}\dc(B)
 \ge\frac{\sqrt{2+\sqrt3}}{4\sqrt3}.
\]
In particular, no positive constant $C$ satisfies
$\dc(B)\sim CB^{-4/3}$.
\end{theorem}

The lower bound is a quartic branch-product argument. An exceptional zero
product can occur even when the selected difference is nonzero; we classify
it before using the product as a lower bound. For the sharp lower limit,
Pell identities construct actual Gaussian inputs, and congruences allow a
dense set of rational balancing scales. Density concerns the scales, not
the resulting heights. For the oscillation, a unit resultant restricts an
auxiliary modulus to half-integer powers of $\eps$. Nonunit resultants
have modulus at least two, so they cannot fill the intervening gap. The
proof also gives an explicit lower bound at each finite height. Its
attainment and the exact upper limit remain open.

\subsection*{Related work}
Finite-height minima, conjugate-product lower bounds and cancellation
constructions are established ingredients in radical approximation.
Angluin and Eisenstat~\cite{AE2004} prove the sharp exponent for the
distance of two positive integer square roots from an integer.
Steinerberger~\cite{Steinerberger2024} places this example in the broader
square-root-sum problem. Dubickas~\cite{Dubickas2024} studies common-cap
minima for signed sums of positive roots and gives cancellation
constructions and several exact exponents. General constructive
separation bounds allow complex algebraic expressions as well;
see Li and Yap~\cite{LiYap2000}. These methods are used here as standard
tools, rather than claimed as new root-separation machinery.

Here ``cyclotomic'' refers to the non-Gaussian multiples of primitive
cube roots of unity; the selected cubic element has quadratic field
degree. Our liminf construction in Lemma~\ref{lem:scaled-family} is the
real approximation of an integer \(h\) by \(m\sqrt3+\sqrt D\), with
\(m=c/2\in\mathbb Z\): its residual is
\(i(h-m\sqrt3-\sqrt D)\). Thus its square-root form is an instance
of the Angluin--Eisenstat setting with one radicand \(3m^2\).
The contribution is the sharp liminf constant and the failure of a
single asymptotic constant for the complete specified Gaussian minimum,
with its integral constraints and unequal height caps. The universal
bounds apply to complex inputs as well as this real reduction; no
classification of all minimizing tuples as real is asserted.
Pell units, the Chinese remainder theorem and irrational-rotation density
are classical ingredients in the integral balancing and the exhaustive
unit/nonunit argument.

\section{The sector and a bound for every branch}\label{sec:sector}

Throughout, absolute values are ordinary complex moduli. Set
\[
 s=i\sqrt3,\qquad \omega=\frac{-1+s}{2},\qquad
 \eps=2+\sqrt3.
\]
For a nonzero complex number whose positive integral power belongs to
\(\G=\mathbb Z[i]\), write
\[
 d(\alpha)=\min\{k\geq1:\alpha^k\in\G\}.
\]
For real \(B\geq1\), the domain of \(\dc(B)\) consists of
\begin{equation}
 \begin{gathered}
 x,A,c\in\G\setminus\{0\},\qquad y^2=A,\qquad y\notin\K,\\
 z\in\{c\omega,c\omega^2\},\qquad
 H(x,A,c):=\max\{|x|,|A|,|c|^3\}\leq B,\qquad x+y-z\ne0.
 \end{gathered}\label{eq:domain}
\end{equation}
Both square roots of \(A\), and both displayed cubic branches, are included.
The condition \(y\notin\K\), where \(\K=\mathbb Q(i)\), is equivalent to
\(A\) being a nonsquare in \(\G\): a square root in \(\K\) is integral over
\(\G\), and \(\G\) is integrally closed. Thus \(d(x)=1\), \(d(y)=2\),
and \(d(z)=3\). In the last assertion, both \(\omega\) and \(\omega^2\)
are outside \(\K\), as are the squares of their nonzero Gaussian multiples.
Conversely, if \(z^3=c^3\) and \(d(z)=3\), these are precisely the two
possible branches; the Gaussian branch \(c\) has order one. The Gaussian
cube root \(c\) is unique, since \(\K\) has no nontrivial cube root of unity.

The bounded set in \eqref{eq:domain} is finite. It contains a nonzero
residual for every \(B\geq1\), for example with \(x=c=1\) and \(A=i\):
the quartic below has value \(8-3i\ne0\), ruling out a zero residual
at these values.
Consequently \(\dc(B)\) is a well-defined positive minimum for every such
\(B\). Negative, imaginary and mixed Gaussian inputs and Gaussian units
are all included. No choice of a principal square root is part of this
minimum.

\begin{lemma}[The quartic product and its zero case]\label{lem:quartic}
For an admissible triple, put \(r=x+y-z\), and let \(z'\) be the other
non-Gaussian cubic branch. Then
\begin{align}
 Q_4&=(x^2+cx+c^2+A)^2-A(2x+c)^2\in\G,\label{eq:quartic}\\
 Q_4&=r(r-2y)\bigl(r+z-z'\bigr)
                   \bigl(r-2y+z-z'\bigr),\label{eq:product}\\
 |z-z'|&=\sqrt3\,|c|.\nonumber
\end{align}
If \(Q_4=0\), then necessarily
\[
 A=-3x^2,\qquad c=-2x.
\]
The selected residual is then either zero or one of \(2sx,-2sx\).
In particular, a selected nonzero residual in this exceptional case has
modulus at least \(2\sqrt3\).
\end{lemma}

\begin{proof}
Multiplying \((x+y-c\omega)(x+y-c\omega^2)\) gives
\((x+y)^2+c(x+y)+c^2\). Multiplication by the same expression with
\(y\) replaced by \(-y\) proves \eqref{eq:quartic}--\eqref{eq:product}.
This uses an exact product, with no irreducibility assumption.

If one factor vanishes, some sign \(\sigma\in\{1,-1\}\) and some branch
\(\zeta\in\{c\omega,c\omega^2\}\) satisfy \(x+\sigma y=\zeta\).
Cubing this equality gives
\[
 c^3=x^3+3Ax+\sigma y(3x^2+A).
\]
If \(3x^2+A\ne0\), it follows that \(y\in\K\), contrary to admission.
Therefore \(A=-3x^2\), and then \(c^3=-8x^3\), so \(c=-2x\).
The square roots of \(A\) are \(sx,-sx\), and the two non-Gaussian
cubic roots are \(x(1+s),x(1-s)\). Listing their four residuals gives
the assertion. Since \(x\ne0\) is Gaussian integral, \(|x|\geq1\).
\end{proof}

\begin{proposition}[Uniform quartic lower bound]\label{prop:lower}
For every \(B\geq1\),
\begin{equation}
 \dc(B)\geq L_4(B):=
 \frac{1}{(1+2\sqrt B)(1+\sqrt3 B^{1/3})
                     (1+2\sqrt B+\sqrt3 B^{1/3})}.
 \label{eq:lower}
\end{equation}
In particular, \(B^{4/3}L_4(B)\longrightarrow1/(4\sqrt3)\).
\end{proposition}

\begin{proof}
Write \(\rho=|r|\). If \(Q_4\ne0\), Gaussian integrality and
\eqref{eq:product} imply
\begin{equation}
 1\leq\rho(\rho+2\sqrt B)(\rho+\sqrt3 B^{1/3})
                       (\rho+2\sqrt B+\sqrt3 B^{1/3}).\label{eq:bound-product}
\end{equation}
For \(\rho\leq1\), replace \(\rho\) by one in the other three factors.
For \(\rho>1\), \eqref{eq:lower} is immediate. The case \(Q_4=0\) is
covered by Lemma~\ref{lem:quartic}. Taking the limit in the explicit
denominator gives the final assertion.
\end{proof}

The same proof covers the coinciding quadratic-field case
\(K(y)=K(s)\), as well as reducible quartics: the four-factor identity
does not require the factors to be distinct conjugates.
The minimum is defined directly by \eqref{eq:domain}; no polynomial
parametrization of the inputs is assumed.

\section{Integral Pell families and the sharp lower limit}\label{sec:pell}

Define positive integers \(p_j,n_j\) for \(j\geq1\) by
\begin{equation}
 p_j+n_j\sqrt3=\eps^j.
 \label{eq:pell-definition}
\end{equation}
Thus \(p_j^2-3n_j^2=1\). The fifth power below is useful because its
factorization lets the construction assign sizes \(n_j^2\) and \(n_j^3\)
to \(c\) and \(h\), respectively. Their cube and square then have the
same size, while a rational scale can balance the two active height caps.
In this section set
\begin{align}
 F_+&=4p_j^2+2p_j-1,&F_-&=4p_j^2-2p_j-1,\nonumber\\
 N&=n_jF_+F_-=n_{5j},&
 P&=16p_j^5-20p_j^3+5p_j=p_{5j}.
 \label{eq:fifth-power}
\end{align}
These identities follow by expanding \(\eps^{5j}\); in particular,
\(P^2-3N^2=1\).

\begin{lemma}[An admitted scaled family]\label{lem:scaled-family}
Fix \(a>0\) rational, and suppose that an unbounded set of positive indices
\(j\) makes
\begin{equation}
 c=aF_+\text{ a positive even integer},\qquad
 h=n_jF_-/a\text{ a positive integer}.
 \label{eq:integral-scales}
\end{equation}
For all sufficiently large indices in that set, put
\begin{equation}
 \begin{split}
 D&=h^2+3c^2/4-P,\qquad x=-c/2+ih,\qquad A=-D,\\
 y&=-i\sqrt D,\qquad z=c\omega=-c/2+i\sqrt3 c/2,
 \end{split}\label{eq:family}
\end{equation}
where \(\sqrt D>0\). Then these inputs are admitted, \(Q_4=1\), and
\begin{equation}
 x+y-z=i\rho,\qquad
 \rho=\frac{1}{(P+\sqrt3N)(h-\sqrt3c/2+\sqrt D)}>0.
 \label{eq:literal-residual}
\end{equation}
Writing \(n=n_j\), their asymptotics for this fixed scale are
\begin{align}
 c&\sim12a n^2,& h&\sim12n^3/a,&
 \rho&\sim\frac{a}{6912\sqrt3}n^{-8},\label{eq:family-asymptotics}\\
 \frac{D}{c^3}&\longrightarrow\frac{1}{12a^5},&
 \frac{|x|}{c^3}&\longrightarrow0.\label{eq:height-limits}
\end{align}
If \(a>12^{-1/5}\), the exact height is eventually \(H(x,A,c)=c^3\), and
\begin{equation}
 (c^3)^{4/3}\rho\longrightarrow\sqrt3\,a^5.
 \label{eq:scale-constant}
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:fifth-power}, \(ch=N\). Set \(t=\sqrt3c/2\) and
\(\eta=P-\sqrt3N=1/(P+\sqrt3N)\). Then \(0<\eta<1\) and
\begin{equation}
 D=(h-t)^2-\eta.\label{eq:unsquared}
\end{equation}
For fixed \(a\), \(h/c\to\infty\), so eventually \(h-t>1\) and \(D>0\).
The integer \(D\) is then a nonzero radicand. Moreover,
\(0<\sqrt D<h-t\), and rationalizing \(h-t-\sqrt D\) gives
\eqref{eq:literal-residual}. This is an equality for the stated square and
cubic phases, not a conclusion inferred solely from a squared equation.

To verify the norm and the exact order, use the identity
\begin{equation}
 Q_4=V^2+3W^2,\qquad
 V=x^2+cx-c^2/2-A,\qquad W=c(x+c/2).
 \label{eq:vw}
\end{equation}
For \eqref{eq:family}, one has \(V=-P\), \(W=iN\), hence \(Q_4=1\).
If \(D=k^2\) for an integer \(k>0\), this same identity factors as
\begin{equation}
 \bigl((h-k)^2-3c^2/4\bigr)
 \bigl((h+k)^2-3c^2/4\bigr)=1.\label{eq:nonsquare}
\end{equation}
Both factors are integers. They would have to be both one or both minus
one, whereas their difference is \(4hk>0\). This contradiction proves that
\(D\) is nonsquare. A Gaussian square equal to \(-D<0\) would have a purely
imaginary square root and would make \(D\) an integer square. Thus \(y\)
has exact order two. The element \(x\) is a nonzero Gaussian integer and
\(z\) has exact order three as in Section~\ref{sec:sector}.

Since \(p_j\sim\sqrt3 n_j\), the formulas give
\(F_\pm\sim12n^2\), \(N\sim144n^5\), and
\(P\sim\sqrt3N\). Also \(\sqrt D\sim h\), because \(t/h\to0\).
Substitution into \eqref{eq:literal-residual} proves
\eqref{eq:family-asymptotics}, and then \eqref{eq:height-limits} follows
from \eqref{eq:family}. When \(a>12^{-1/5}\), its first limiting ratio is
strictly below one, and its second is zero; this proves the claimed exact
height. Finally, \(c^4\rho\to12^4a^5/(6912\sqrt3)=\sqrt3a^5\).
Every threshold here may depend on the fixed scale \(a\).
\end{proof}

\begin{proposition}[Order at every sufficiently large height]\label{prop:theta}
One has \(\dc(B)=\Theta(B^{-4/3})\) as \(B\to\infty\).
\end{proposition}

\begin{proof}
Take \(a=2\) and even indices \(j\geq4\). The recurrence from
\eqref{eq:pell-definition} makes \(n_j\) even for even \(j\), so
\eqref{eq:integral-scales} holds. The general lemma suffices for eventual
admission, but the stated starting index can also be checked directly.
For \(p_j\geq2\), \(F_->F_+/2\), whence
\[
 \frac hc=\frac{n_jF_-}{4F_+}>\frac{n_j}{8}\geq7
 \qquad(j\geq4\text{ even}).
\]
Thus \(h-\sqrt3c/2>1\) and \(D>0\). Also \(F_+>4p_j^2>12n_j^2\), so
\[
 \frac{h^2}{c^3}
 =\frac{n_j^2F_-^2}{32F_+^3}<\frac1{384}.
\]
It follows that \(D<c^3(1/384+3/(4c))<c^3\), and
\(|x|^2=h^2+c^2/4<c^3/384+c^2/4<c^6\), using \(c\geq2\).
Consequently \(B_j=c^3\) is the exact height throughout this range.
The preceding nonsquare and literal-phase argument applies unchanged.
The smaller even index \(j=2\) gives \(D=0\) and is excluded.

By \eqref{eq:scale-constant}, \(B_j^{4/3}\rho_j\to32\sqrt3\).
The cutoffs \(B_j\) increase, and
\(B_{j+2}/B_j\to\eps^{12}<\infty\). Given a large \(B\), choose the
largest even \(j\) with \(B_j\leq B\). Then
\[
 B^{4/3}\dc(B)\leq
 (B_{j+2}/B_j)^{4/3}\,B_j^{4/3}\rho_j,
\]
which is bounded. This proves the upper order estimate. The lower estimate
is Proposition~\ref{prop:lower}. The argument transfers an order estimate,
not the subsequence's constant, to all cutoffs.
\end{proof}

\begin{lemma}[Actual integral progressions for a dense set of scales]
\label{lem:dense-scales}
For every pair of positive integers \(r_0,s_0\), the scale
\(a=2^{r_0}/11^{s_0}\) satisfies \eqref{eq:integral-scales} on an unbounded
arithmetic progression of positive indices. These scales are dense in
\((0,\infty)\).
\end{lemma}

\begin{proof}
All congruences in this proof are coordinatewise in \(\mathbb Z[\sqrt3]\).
The prime eleven is convenient already because \(p_2=7\) gives
\(F_+(p_2)=209=11\cdot19\). Direct powering gives
\[
 p_{10}=262087,\quad n_{10}=151316,\quad
 \eps^{10}\equiv1+66\sqrt3\pmod{121},\quad
 \eps^{40}\equiv1+22\sqrt3\pmod{121}.
\]
For \(u=1+11v\) with \(v\in\mathbb Z[\sqrt3]\), binomial expansion gives
\(u^{11^k}\equiv1+11^{k+1}v\pmod{11^{k+2}}\) for integers \(k\ge0\). Hence
\begin{equation}
 n_{40\cdot11^{s_0-1}}
       \equiv2\cdot11^{s_0}\pmod{11^{s_0+1}}.\label{eq:valuation}
\end{equation}
Set \(j_{s_0}=8\cdot11^{s_0-1}\) and
\(M_{s_0}=10\cdot11^{s_0-1}\). Since \(j_{s_0}\equiv8\pmod{10}\)
and \(\eps^{10}\equiv1\pmod{11}\),
\[
 p_{j_{s_0}}\equiv n_{j_{s_0}}\equiv7\pmod{11},\qquad
 F_-(p_{j_{s_0}})\equiv5\pmod{11}.
\]
In \eqref{eq:fifth-power}, the other two factors in
\(n_{5j}=n_jF_+F_-\) are therefore units modulo eleven at \(j=j_{s_0}\).
Equation~\eqref{eq:valuation} proves that \(F_+\) has exact eleven-adic
valuation \(s_0\) there. The same binomial argument shows
\(\eps^{M_{s_0}}\equiv1\pmod{11^{s_0}}\). Thus
\begin{equation}
 j\equiv j_{s_0}\pmod{M_{s_0}}
 \quad\Longrightarrow\quad 11^{s_0}\mid F_+(p_j).
 \label{eq:eleven-progression}
\end{equation}

For the other prime, \(\eps^2=7+4\sqrt3\equiv1\pmod2\); repeated
squaring gives \(\eps^{2^k}\equiv1\pmod{2^k}\) for \(k\geq1\).
In particular, \(2^{r_0}\mid n_j\) whenever \(2^{r_0+1}\mid j\).
The congruences
\begin{equation}
 j\equiv j_{s_0}\pmod{M_{s_0}},\qquad
 j\equiv0\pmod{2^{r_0+1}}\label{eq:crt}
\end{equation}
are compatible, because their moduli have greatest common divisor two and
\(j_{s_0}\) is even. The Chinese remainder theorem supplies an unbounded
progression. Explicitly, take
\[
 j=2\cdot11^{s_0-1}(4+5k),\qquad
 4+5k\equiv0\pmod{2^{r_0}}.
\]
Since five is invertible modulo \(2^{r_0}\), one residue class of \(k\)
exists, and its sufficiently large positive members give these indices.
On this progression, \(F_+/11^{s_0}\) is an odd integer, since \(F_+\) is
odd. Hence \(c=2^{r_0}F_+/11^{s_0}\) is even, and
\(h=11^{s_0}n_jF_-/2^{r_0}\) is integral, as required.

Finally, \(\log11/\log2\) is irrational by unique prime factorization.
The density of irrational rotations therefore makes
\(\{r_0\log2-s_0\log11:r_0,s_0\geq1\}\) dense in \(\mathbb R\).
Indeed, approximate the target modulo \(\log2\) using infinitely many arbitrarily
large \(s_0\), and choose the nearby integer \(r_0\); it is then positive.
Exponentiating proves the density assertion. This density concerns scales;
\eqref{eq:crt} supplies the actual integral inputs for each chosen scale.
\end{proof}

For example, \(r_0=3,s_0=1\) gives the scale \(a=8/11\). Its two index
congruences are \(j\equiv8\pmod{10}\) and \(j\equiv0\pmod{16}\), or
\(j\equiv48\pmod{80}\). Hence \(c=8F_+/11\) is even and
\(h=11n_jF_-/8\) is integral on this actual progression. Since
\(12\cdot8^5>11^5\), this scale exceeds \(12^{-1/5}\), and eventually
has the exact height and limiting constant from
Lemma~\ref{lem:scaled-family}. The example does not assert that its first
index has already reached every asymptotic threshold.

\begin{proposition}[The sharp lower limit]\label{prop:liminf}
\begin{equation}
 \liminf_{B\to\infty} B^{4/3}\dc(B)=\frac1{4\sqrt3}.
 \label{eq:sharp-liminf}
\end{equation}
\end{proposition}

\begin{proof}
The lower inequality follows from Proposition~\ref{prop:lower}. Given
\(\delta>0\), use Lemma~\ref{lem:dense-scales} to choose one fixed scale
\(a>12^{-1/5}\) with
\[
 \sqrt3a^5<\frac1{4\sqrt3}+\delta.
\]
Along its unbounded integral progression, Lemma~\ref{lem:scaled-family}
gives admitted inputs with exact heights \(B=c^3\to\infty\) and
\(B^{4/3}\rho\to\sqrt3a^5\). Since \(\dc(B)\leq\rho\) at these
heights, the liminf is at most the displayed upper bound. Let
\(\delta\downarrow0\). The scale is chosen before its index threshold;
no threshold uniform in \(a\), nor density of constructed heights, has
been assumed.
\end{proof}

\section{Norm levels and the oscillation}\label{sec:oscillation}

The sharp constant can be approached along suitable integral Pell families.
The next argument shows why it cannot describe all large heights. It uses
an arithmetic restriction on the quartic, valid for every admitted input.

\begin{lemma}[The nonunit gap and the half-unit levels]\label{lem:levels}
Define Gaussian integers
\begin{equation}
 q=2x^2+2cx-c^2-2A,\qquad n=c(2x+c).
 \label{eq:qn}
\end{equation}
Then
\begin{equation}
 q\equiv n\pmod2,\qquad q^2+3n^2=4Q_4.
 \label{eq:qn-norm}
\end{equation}
If \(Q_4\ne0\) is a Gaussian nonunit, then \(|Q_4|\geq2\).
If \(Q_4\) is any Gaussian unit, each of
\[
 w=(q+ns)/2,\qquad w'=(q-ns)/2
\]
has modulus \(\eps^{k/2}\) for an integer \(k\). Both even and odd
values of \(k\) must be retained.
\end{lemma}

\begin{proof}
The first identity follows directly from \eqref{eq:qn}; the second follows
from four times the quadratic norm identity \eqref{eq:vw}. More explicitly, \(q=2V\) and
\(n=2W\) in that identity. Write \(q=n+2k_0\), with \(k_0\in\G\).
Multiplying \(w\) by its complex conjugate gives
\begin{equation}
 |w|^2=a_0+b_0\sqrt3,\qquad
 \begin{cases}
 a_0=|n|^2+|k_0|^2+\operatorname{Re}(n\overline{k_0})\in\mathbb Z,\\
 b_0=-\operatorname{Im}(n\overline{k_0})\in\mathbb Z.
 \end{cases}\label{eq:real-norm}
\end{equation}
Let \(\tau\) be the automorphism of \(\mathbb Q(i,\sqrt3)\) fixing
\(i\) and sending \(\sqrt3\) to \(-\sqrt3\). It maps \(w\) to \(w'\)
and commutes with complex conjugation, as is seen on the two generators.
Consequently its action on \(|w|^2=w\overline w\) gives
\(\tau(|w|^2)=|w'|^2=a_0-b_0\sqrt3\). As \(ww'=Q_4\),
\begin{equation}
 a_0^2-3b_0^2=|Q_4|^2.\label{eq:pell-norm}
\end{equation}
For \(Q_4\ne0\), both real conjugates are positive. Equation
\eqref{eq:pell-norm} excludes \(|Q_4|^2=2\) by reduction modulo three;
\(|Q_4|^2=3\) is impossible for a Gaussian integer, since three is not
a sum of two integer squares. The only other positive Gaussian squared
norm below four is one, the unit case. This proves the nonunit gap.

In the unit case, \(a_0+b_0\sqrt3\) is a totally positive norm-one unit
of \(\mathbb Z[\sqrt3]\). These are exactly \(\eps^j\), \(j\in\mathbb Z\).
For an elementary proof, such a unit larger than one has \(b_0>0\) and
\(a_0\geq2\), so its least possible value is \(2+\sqrt3\). Multiplying
by a suitable integral power of \(2-\sqrt3\) puts it in \([1,\eps)\)
while keeping both coefficients integral, norm one and both conjugates
positive. Minimality forces that value to be one. Thus
\(|w|=\eps^{j/2}\), while \(|w'|=\eps^{-j/2}\).

Odd exponents actually occur among the admitted inputs: take
\(x=-1,c=1,A=-i\). Then \(Q_4=-i\), and
\((x-c\omega)^2-A=i+\omega\), whose squared modulus is \(2+\sqrt3\).
Here \(A\) is nonsquare, and Lemma~\ref{lem:quartic} rules out a zero
residual. This example establishes the need for half-powers; it does not
assert that such an input attains the minimum.
\end{proof}

\begin{proposition}[An explicit staircase lower bound]\label{prop:staircase}
For \(B\geq1\), let
\begin{equation}
 \begin{split}
 M(B)&=(1+\sqrt3B^{1/3})(1+\sqrt3B^{1/3}+2\sqrt B),\\
 F(B)&=\max\{\eps^{k/2}:k\in\mathbb Z,\ \eps^{k/2}\leq M(B)\}.
 \end{split}\label{eq:staircase-def}
\end{equation}
Then
\begin{equation}
 \dc(B)\geq\frac1{(1+2\sqrt B)F(B)}
             =\frac{M(B)}{F(B)}\,L_4(B).
 \label{eq:staircase}
\end{equation}
The factor \(M(B)/F(B)\) lies in \([1,\sqrt\eps)\).
\end{proposition}

\begin{proof}
For any selected residual, put \(\rho=|r|\) and
\begin{align*}
 u&=(x-z)^2-A=r(r-2y),\\
 u'&=(x-z')^2-A=(r+z-z')(r+z-z'-2y).
\end{align*}
Writing the selected branch as \(z=c(-1+\sigma s)/2\), with
\(\sigma\in\{1,-1\}\), gives explicitly
\[
 u=(q-\sigma ns)/2,\qquad u'=(q+\sigma ns)/2,\qquad uu'=Q_4.
\]
If
\(\rho\leq1\), then
\begin{equation}
 |u|\leq\rho(1+2\sqrt B),\qquad |u'|\leq M(B).
 \label{eq:two-factor-bounds}
\end{equation}
For a Gaussian unit \(Q_4\), Lemma~\ref{lem:levels} implies
\(|u'|\leq F(B)\), and \(|u|=1/|u'|\geq1/F(B)\). This proves
\eqref{eq:staircase} in the unit case.

For a nonzero nonunit, \(|Q_4|\geq2\) improves
\eqref{eq:bound-product} to \(\rho\geq2L_4(B)\) when \(\rho\leq1\).
The consecutive allowed levels have ratio \(\sqrt\eps<2\), so
\[
 F(B)>M(B)/\sqrt\eps,
 \qquad \frac{M(B)}{F(B)}<\sqrt\eps<2.
\]
This proves the same bound for nonunits. Finally, \(F(B)\geq1\), so the
right side of \eqref{eq:staircase} is at most one. Thus \(\rho>1\) is
immediate, and the zero-quartic case follows from
Lemma~\ref{lem:quartic}. These cases exhaust all admitted inputs. The
displayed ratio bounds also prove the final assertion.
\end{proof}

\begin{proposition}[A strict separation between the two limits]
\label{prop:limsup}
\begin{equation}
 \limsup_{B\to\infty}B^{4/3}\dc(B)
       \geq\frac{\sqrt{2+\sqrt3}}{4\sqrt3}.
 \label{eq:limsup}
\end{equation}
Consequently \(\dc(B)\) has no asymptotic equivalent \(K_0B^{-4/3}\)
with \(K_0>0\).
\end{proposition}

\begin{proof}
Fix \(\theta\) with \(1/\sqrt\eps<\theta<1\). The function \(M\) is
continuous, strictly increasing and unbounded on \([1,\infty)\), so for
each sufficiently large integer \(j\) there is a unique real cutoff
\(B_j\) with
\[
 M(B_j)=\theta\eps^{(j+1)/2}.
\]
The choice of \(\theta\) puts this value strictly between
\(\eps^{j/2}\) and \(\eps^{(j+1)/2}\), hence
\(F(B_j)=\eps^{j/2}\). Since
\(M(B)\sim2\sqrt3 B^{5/6}\), Proposition~\ref{prop:staircase} gives
\[
 \liminf_{j\to\infty}B_j^{4/3}\dc(B_j)
 \geq\lim_{j\to\infty}
 \frac{B_j^{4/3}}{(1+2\sqrt{B_j})\eps^{j/2}}
 =\frac{\theta\sqrt\eps}{4\sqrt3}.
\]
Take \(\theta\uparrow1\) after this fixed-sequence limit. This proves
\eqref{eq:limsup}. It is strictly larger than the liminf in
Proposition~\ref{prop:liminf}, which proves nonconvergence. There is no
uniform-in-\(\theta\) threshold requirement. If only integer cutoffs are
desired, rounding \(B_j\) changes \(M(B_j)\) by a relative \(o(1)\);
the fixed margin between the levels preserves the same conclusion.
\end{proof}

The envelope \eqref{eq:staircase} is a lower bound, not an assertion of
attainment. Neither the exact limsup nor a classification of all minimizing
tuples is supplied by this argument. Proposition~\ref{prop:theta},
Proposition~\ref{prop:liminf} and Proposition~\ref{prop:limsup} prove the
three assertions of Theorem~\ref{thm:main} within precisely the domain
\eqref{eq:domain}.

\begin{remark}[Finite-height values]\label{rem:finite-examples}
Let \(S(B)=1/((1+2\sqrt B)F(B))\), the lower bound in
\eqref{eq:staircase}. Two admitted examples illustrate its unit levels.
First take
\[
 x=2-14i,\quad A=-111,\quad c=-4,\quad
 y=i\sqrt{111},\quad z=c\omega.
\]
Its height is \(H=111\), its quartic is \(Q_4=1\), and its actual
residual is \(-i\rho\), where
\(\rho=14-2\sqrt3-\sqrt{111}>0\). Here \(F(H)=\eps^4\).
For a genuinely complex example, set
\[
 x=58-23i,\quad A=1947-1461i,\quad c=-12-6i,\quad z=c\omega,
\]
and, writing \(R=\sqrt{5925330}\), choose
\[
 y=-\sqrt{(R+1947)/2}+i\sqrt{(R-1947)/2}.
\]
Then \(y^2=A\), \(H=R\), \(Q_4=-1\), and \(F(H)=\eps^6\).
The integer \(111\) and the Gaussian norm \(5925330\) are nonsquares,
so both square radicals have exact order two; the cubic phases have
exact order three. Direct interval evaluation gives the following
values, rounded to the displayed digits:
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Example & \(H^{4/3}\rho\) & \(\rho/S(H)\)\\
\midrule
Real reduction & \(0.1305000\) & \(1.047446\)\\
Complex inputs & \(0.1228141\) & \(1.010134\)\\
\bottomrule
\end{tabular}
\end{center}
Exact Gaussian arithmetic and rational interval bounds for the radicals
are supplied with the support. In each case \(\rho>S(H)>0\); neither
example is asserted to minimize the sector or attain the lower bound.
Their scaled values fall below \(1/(4\sqrt3)\). That constant describes
the limiting lower value as \(B\to\infty\), while the finite-height
inequality is the explicit bound \eqref{eq:staircase}.
\end{remark}

\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection*{Scope and further directions}
The minimum ranges over the whole stated cyclotomic sector, including
complex Gaussian radicands, units, both square roots, both non-Gaussian
cubic branches and the coinciding-field case \(K(y)=K(s)\).
It is not restricted to the Pell family used for the upper bound.
A selected zero difference is removed by definition, whereas a nonzero
difference with a zero conjugate remains in the domain and is treated
in the proof. The minimum is defined directly by \eqref{eq:domain};
no polynomial parametrization of the inputs is assumed.

Determining the exact upper limit, deciding which portions of the finite
lower envelope are attained, and studying the unrestricted square-plus-cube
minimum are separate questions. The density argument provides a sequence
for each fixed admissible scale; it does not give a common threshold for
all scales or a sharp asymptotic equivalent at every height.

\subsection*{Research standard, status and verification}
Preparation and assurance reporting follow AIM-R v2.6 Accepted
\cite{aimr}. The principal results retain \emph{candidate} status, supported
by the written general proofs and adversarial AI review of an earlier draft,
with affected corrections checked for this edition. The accompanying Public Research Assurance Record and
Verification and Reproducibility Report identify those scopes. The proof
uses elementary polynomial identities, integer congruences, Pell units
and density of irrational rotations. The finite exact-arithmetic checks
illustrate and test identities and implementation behavior; they do not
prove the universal estimates, density or limiting arguments. No formal
proof or qualified-human verification is credited.

\subsection*{AI assistance and actual human assessment}
OpenAI GPT and Codex systems assisted with derivation, programming,
literature comparison and exposition. Claude (Anthropic) and GPT systems
provided adversarial AI review of an earlier draft; the accompanying
report records the scopes and affected-edition checks.
Robert Barritz selected the target and scope, commissioned the investigation
and its reviews, and retains responsibility for faithful presentation,
release decisions and corrections. Those leadership actions are distinct
from technical mathematical verification. The current records do not
establish a qualified human examination of the complete argument or a
formalization; neither is credited.

\subsection*{Tools and computational resources}
The supporting diagnostic programs use exact integer arithmetic and
rational arithmetic in the Python standard library. Their reproduction
requires no computer algebra solver, accelerator, network connection or
external AI service. The two finite-height illustrations are checked with exact Gaussian
arithmetic and rigorous rational intervals. Independent reviewer programs
also used SymPy, mpmath and NumPy; their symbolic, high-precision and
floating-point roles are distinguished in the report. The decisive mathematical
argument is printed here. The report supplies commands, expected outputs
and the measured scope of the finite checks; AI-service inference costs
were not measured.

\subsection*{Reproducibility and supporting material}
The matching support archive is
\texttt{GRS\_Cyclotomic\_Support\_draft2\_20261026.zip}.
Its \texttt{README.md} distinguishes reading the proof, checking file
identities and replaying the finite diagnostics.
The \texttt{Verification\_and\_Reproducibility\_Report.md},
\texttt{PROOF\_MAP.json} and \texttt{AI\_AUDIT.md} give the exact
claims, dependencies, branch cases and nonclaims. Source and compact
certificates are supplied without requiring an AI conversation. The
article filename and its exact identity are recorded with the support;
file identity and successful reproduction are separate from proof review.

\subsection*{Reuse and declarations}
Original article text, code and data follow the author's CC0~1.0 Universal
policy, subject to applicable rights and notices for cited third-party
material. The support records those distinctions.

\subsection*{Corrections}
Robert Barritz is responsible for receiving and acting on material reports.
Reports should identify the edition and affected statement through
\url{https://tally.so/r/XxVr7O}. This address is printed for use with a
downloaded copy. The AIM-R correction process preserves affected released
editions and links substantive corrections to them; its normal
acknowledgement and interim-status deadlines apply. A credible report
that a load-bearing argument cannot be followed is also a material report
requiring examination.


\begin{thebibliography}{9}
\bibitem{AE2004}
D.~Angluin and S.~Eisenstat,
\emph{How close can $\sqrt a+\sqrt b$ be to an integer?},
Yale University Department of Computer Science Technical Report
YALEU/DCS/TR-1279, February 2004, 4 pp.
\url{https://www.cs.yale.edu/publications/techreports/tr1279.pdf}.

\bibitem{Dubickas2024}
A.~Dubickas,
\emph{Approximate equality for two sums of roots},
Journal of Complexity \textbf{84} (2024), article 101866, 21 pp.
\href{https://doi.org/10.1016/j.jco.2024.101866}{doi:10.1016/j.jco.2024.101866}.
Author-hosted text:
\url{https://klevas.mif.vu.lt/~dubickas/files/dvifai/approx-equal.pdf}.

\bibitem{Steinerberger2024}
S.~Steinerberger,
\emph{Sums of square roots that are close to an integer},
arXiv:2401.10152v6, 4 March 2024.
\url{https://arxiv.org/abs/2401.10152v6}.

\bibitem{LiYap2000}
C.~Li and C.~Yap,
\emph{A new constructive root bound for algebraic expressions},
author-hosted extended abstract, 7 July 2000.
\url{https://cs.nyu.edu/exact/doc/rootBd_abs.pdf}.

\bibitem{aimr}
R.~Barritz,
\emph{AI Assisted Mathematical Research Public Release Standard (AIM-R Standard)},
version 2.6 Accepted, 22 October 2026.
\href{https://doi.org/10.5281/zenodo.23575097}{doi:10.5281/zenodo.23575097}.
\end{thebibliography}
\end{document}